\documentclass[11pt]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},pdftitle={Frobenius prediction and a sharp quadratic density gap for a binomial supercongruence}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}\DeclareMathOperator{\Gal}{Gal}
\definecolor{externalgreen}{RGB}{0,100,60}
\hypersetup{colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=externalgreen}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\title[Frobenius prediction and a sharp density gap]{Frobenius prediction and a sharp quadratic density gap for a binomial supercongruence}
\author{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\begin{abstract}
At base four, predicting the vanishing of a truncated binomial sum
with any fixed advantage over chance requires a Galois extension
of degree at least $q^{1-o(1)}$, where $q\ge2$ is the reduced denominator
of the upper parameter. We determine the minimal detecting field and
classify the fifteen denominators admitting detectors of exponent dividing
four. On a single quadratic sign class of any rank the conditional
probability is either one or at most $5/6$. We determine all denominators
at both endpoints. A single support sieve treats all ranks using
elementary character-sum bounds and exact integer counts.
We also determine the minimal field recording two normalized products
on the vanishing set. Their distinct values on infinite progressions
disprove the proposed constant evaluations. A separate valuation
obstruction disproves the associated square prediction.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Events and detection}\label{sec:detection}
For a rational number $a$ put $\binom ak=a(a-1)\cdots(a-k+1)/k!$ and $\binom a0=1$. For $m\in\Q^\times$ and a prime $p$ put
\[
 S_{a,p}(m)=\sum_{k=0}^{p-1}\binom{2k}{k}\binom ak\binom{-1-a}k m^{-k}.
\]
All prime densities below refer to rational primes. We omit the finitely many primes at which the base is not a unit, those dividing a denominator or at which a specified curve or field has bad reduction or ramification. A \emph{detector} is a finite Galois extension $L/\Q$ and a conjugacy-invariant subset of its Galois group whose prime set equals $S_{a,p}(m)\equiv0\pmod{p^2}$ up to finitely many primes.
An approximate predictor uses the same data and is scored by the natural
density of its correct answers. We study $m=4$. The local question is
the divisibility premise of Sun's conjecture~\cite[Conjecture~5.51]{sunA}.
Section~\ref{sec:weighted} evaluates the weighted products, classifies
the inert hypotheses and gives counterexamples to the proposed conclusions.

\paragraph{Proof strategy.}
A local polynomial identity reduces the event to membership in a
translated half of the cyclotomic units. The intersection with this
cyclotomic field determines the best possible predictor by conditional
averaging. Fourth powers then give a finite test for restricted
exponents. For quadratic data we bound the sum of character correlations
over each prime support, and count affine cells on the surviving levels.

First take $m=4$, $a=-A/q$ with $q\ge2$ and $\gcd(A,q)=1$. Write $M=2q$, $G=(\Z/M\Z)^\times$, $K=\Q(\zeta_M)$, where $\zeta_M=\exp(2\pi i/M)$. The half-interval sign $e$ equals $+1$ on units with least positive representative below $q$ and $-1$ on the other units. Write $k=0$ if $A$ is odd and $k=1$ otherwise, and let $\alpha=A+kq$. 
We give a polynomial proof of the needed part of Sun's local
evaluation~\cite[Theorem~2.1]{sunS}. For odd $p\nmid q$ let $\Z_{(p)}$ denote the rational numbers with denominator prime to $p$ and set
$\mathcal F_p(X)=S_{X,p}(4)\in\Z_{(p)}[X]$ and let $0\le r<p$ represent
$a$ modulo $p$. The polynomial is invariant under $X\mapsto-1-X$.
Let $P_j$ denote the Legendre polynomial normalized by $P_j(1)=1$. For $0\le j<p$ the terminating Legendre square identity gives
\[
 \mathcal F_p(j)=P_j(0)^2,\qquad
 P_j(0)=\begin{cases}0&j\text{ odd},\\
 (-1)^{j/2}2^{-j}\binom j{j/2}&j\text{ even}.\end{cases}
\]

For completeness put $z=1-t^2$, $Y=P_j(t)$ and $\theta=z\,d/dz$.
The Legendre equation becomes
$z(1-z)Y''+(1-3z/2)Y'+j(j+1)Y/4=0$, with derivatives in $z$.
Writing this as $Y''+bY'+cY=0$ and differentiating $W=Y^2$ gives
$W^{(3)}+3bW''+(2b^2+b'+4c)W'+(4bc+2c')W=0$.
Substitution and multiplication by $z^3(1-z)$ yield
\[
 [\theta^3-z(\theta-j)(\theta+j+1)(\theta+1/2)]W=0.
\]
The polynomial $W$ in $z$ has constant term one. The ratio of its
coefficients at $k+1$ and $k$ is
$(k-j)(k+j+1)(k+1/2)/(k+1)^3$ for $0\le k<j$.
These are exactly the successive ratios of the summands defining
$\mathcal F_p(j)$ at $z=1$. The values at zero follow by taking the coefficient
of $u^j$ in $(1+u^2)^{-1/2}$.
Thus for odd $r$ both $r$ and $r-p=-1-(p-1-r)$ are exact roots.
The two monic linear factors divide $\mathcal F_p$ jointly over $\Z_{(p)}$,
by successive monic division and evaluation at the second root.
Both are multiples of $p$ at $X=a$. For even $r$, $\mathcal F_p(a)$ is already
a unit modulo $p$, since $r<p$. This proves the parity test.

For $p>|A|+q$ choose $0<b<q$ congruent to $Ap^{-1}$ modulo $q$.
Then $0<bp-A<pq$ and $r=(bp-A)/q$. If the least positive
representative of $\alpha p^{-1}$ modulo $2q$ is $b+\delta q$,
$\delta\in\{0,1\}$, multiplication by $p$ gives
$r+\delta p\equiv k\pmod2$. Therefore the event holds exactly when
\[
 F_A(p)=-1,\qquad F_A(v)=(-1)^k e(\alpha v^{-1}).
\]
 Pairing $v$ with $-v$ exchanges the signs. Dirichlet equidistribution on $G$ therefore gives each sign density $1/2$. The smallest field giving an exact prediction is $K^J$ with $J=\{v\in G:e(vu)=e(u)\text{ for all }u\in G\}$. Indeed a translation from $\Gal(K/(K\cap L))$ preserves any predicate that factors through $L$. Every conjugacy class of $KL$ has positive prime density by Chebotarev~\cite{neuk}, so agreement at density one forces precisely this invariance. Conversely the predicate factors through $G/J$.

\smallskip
\begin{center}
\begin{tikzpicture}[box/.style={draw=blue!55!black,rounded corners=2pt,
minimum height=10mm,text width=3.32cm,align=center,inner sep=3pt,
font=\footnotesize},flow/.style={-{Stealth[length=1.7mm]},blue!65!black}]
\node[box,fill=blue!3,text width=15.08cm,minimum height=7mm] (s) at (5.88,0) {Half-interval sign $F_A$ and its stabilizer $J$, Section~\ref{sec:detection}};
\node[box,fill=blue!10] (g) at (0,-1.4) {Density gap\\Theorem~\ref{gap}};
\node[box,fill=blue!6] (f) at (3.92,-1.4) {Character estimate\\Lemma~\ref{lem:fourier}};
\node[box,fill=blue!6] (p) at (7.84,-1.4) {Local products\\Lemma~\ref{lem:products}};
\node[box,fill=blue!10] (q) at (11.76,-1.4) {Fourth powers\\Theorem~\ref{th:quartic}};
\node[box,fill=blue!10] (d) at (3.92,-2.87) {Prediction cost\\Theorem~\ref{th:degree}};
\node[box,fill=blue!10] (j) at (7.84,-2.87) {Joint labels\\Theorem~\ref{th:joint}};
\node[box,fill=blue!6] (i) at (11.76,-2.87) {Inert characters\\Corollary~\ref{cor:inert}};
\node[box,fill=blue!10] (c) at (11.76,-4.34) {Counterexamples\\Corollary~\ref{cor:sun}};
\foreach \x in {g,f,p,q} \draw[flow] (s.south -| \x.north)--(\x.north);
\draw[flow] (f)--(d); \draw[flow] (p)--(j); \draw[flow] (d)--(j);
\draw[flow] (j)--(i); \draw[flow] (q)--(i); \draw[flow] (i)--(c);
\end{tikzpicture}
\end{center}
An arrow from one box to another means that a proof in the second
uses the first. Uses that already follow from a chain of arrows are not
always drawn separately.

\section{A sharp field-degree obstruction for statistical prediction}
For a character $\psi:G\to\mathbb C^\times$ put $\widehat F_A(\psi)=|G|^{-1}\sum_{u\in G} F_A(u)\overline{\psi(u)}$. Translation, inversion and multiplication by a sign preserve the multiset of absolute Fourier coefficients. Let $\omega(M)$ count distinct prime divisors.
\begin{lemma}\label{lem:fourier}For every $\epsilon>0$, uniformly in $A,\psi,q$, $|\widehat F_A(\psi)|\ll_\epsilon q^{-1/2+\epsilon}$. All coefficients of even characters are zero.\end{lemma}
\begin{proof}Pair $u$ and $-u$ to obtain the second assertion, including the constant character. For an odd $\psi$ induced by the primitive character $\psi_0$ of conductor $f\mid M$, the corresponding coefficient of $e$ has absolute value $2|\sum_{u<M/2,(u,M)=1}\psi_0(u)|/\varphi(M)$. Delete multiples of the primes of $M$ not dividing $f$ by inclusion--exclusion. This leaves at most $2^{\omega(M)}$ incomplete primitive character sums, each on an initial interval, times constants of modulus at most one. Completion modulo $f$ bounds any such sum by $C\sqrt f(1+\log f)$: complete periods sum to zero, nonzero Fourier coefficients of a primitive character have size at most $\sqrt f$, and the normalized interval kernel at frequency $j$ is at most $\min(1,(2\min(j,f-j))^{-1})$. Hence the bound is at most $C'4^{\omega(M)}(1+\log M)/\sqrt M$ since $\varphi(M)\ge M2^{-\omega(M)}$. For fixed $c>1$, $c^{\omega(M)}\ll_\epsilon M^\epsilon$, by bounding each prime factor above $c^{1/\epsilon}$ separately. Shrinking $\epsilon$ absorbs the logarithm.\end{proof}
\begin{theorem}\label{th:degree}For any finite Galois $L/\Q$ put $F=K\cap L$, $r=[F:\Q]$. If an arbitrary Frobenius predictor on $L$ is correct with density at least $1/2+\delta$, where $\delta>0$, then
\[
 r\gg_\epsilon \delta^2 q^{1-\epsilon}.
\]
In particular $[K^J:\Q]=q^{1-o(1)}$ in logarithmic scale as $q\to\infty$. The exponent one is optimal.\end{theorem}
\begin{proof}The Galois group of $KL$ identifies with the fibre product of $G$ and $\Gal(L/\Q)$ over $\Gal(F/\Q)$. Chebotarev computes every average of a class function by the uniform measure on this finite group. Fixing the full $L$-component leaves the $K$-component uniform on the corresponding coset of $H=\Gal(K/F)$. Thus the optimal prediction given $L$ chooses the majority sign on that coset. It is attainable since $G/H$ is abelian. Write $P_H F_A(u)=|H|^{-1}\sum_{h\in H}F_A(uh)$. The exact optimal accuracy is $\frac12+\frac12\mathbb E|P_H F_A|$. In the Fourier basis the projection retains exactly the $r$ characters in $H^\perp$. By Cauchy--Schwarz and Parseval,
\[
 4\delta^2\le\mathbb E|P_H F_A|^2=\sum_{\psi\in H^\perp}|\widehat F_A(\psi)|^2\ll_\epsilon r q^{-1+\epsilon}.
\]
Taking $L=K^J$ and $\delta=1/2$ gives the lower bound. The field lies in $K$ of degree $\varphi(2q)\le2q$, proving optimality of the logarithmic exponent.\end{proof}
\begin{corollary}\label{cor:bounded}Fix $d\ge1$. Suppose $\Gal(K\cap L/\Q)$ has exponent dividing $d$. On every positive-density union of Frobenius classes of $L$, the conditional vanishing probability differs from $1/2$ by $O_{d,\epsilon}(q^{-1/2+\epsilon})$. If $K\cap L$ is totally real it equals $1/2$ exactly. In particular every odd-exponent intersection gives conditional probability exactly $1/2$.\end{corollary}
\begin{proof}The character group of $G/H$ sits inside the $d$-torsion characters of $G$. The units of each odd prime power are cyclic, and the units of a power of two have at most two cyclic factors. Hence $|H^\perp|\le d^{\omega(M)+1}$. Fourier inversion and Lemma~\ref{lem:fourier} bound the maximum of $|P_H F_A|$ by $O_{d,\epsilon}(q^{-1/2+\epsilon})$. A conditional probability is a weighted average of coset probabilities, so its bound is independent of the number of classes or their total density. For a totally real intersection, $-1\in H$ and pairing $u,-u$ gives the exact equality on every coset. For odd $d$, complex conjugation has trivial restriction. \end{proof}
\section{Classification through fourth powers}
\begin{theorem}\label{th:quartic}A field whose Galois group has exponent dividing four can detect the event at parameter four exactly for the denominators in the following table. The same list applies if only the exponent of $\Gal(K\cap L/\Q)$ is restricted. In the table $C_n$ is cyclic of order $n$ and the second column is $\Gal(K^J/\Q)$.
\[
\begin{array}{l|l}
2,3,4,6,10,12&C_2\\
5,8,30&C_4\\
15,20,24&C_2\times C_4\\
40&C_4^2\\
60&C_2^2\times C_4\\
120&C_2\times C_4^2
\end{array}
\]
\end{theorem}
\begin{proof}By the minimal-field criterion, existence is equivalent to $G^4\subseteq J$. Let $x=q^{1/4}$. For $x\ge127$ there are four distinct odd primes strictly between $x$ and $2^{1/4}x$. Here are the bounds used. For $x\ge396738$ apply Dusart~\cite[Proposition~6.8]{du} successively at $x,1.01x,(1.01)^2x,(1.01)^3x$. The relative increment there is at most $1/(25\log^2 x)<0.01$, and $1.01^4<2^{1/4}$. For $127\le x<396738$ a sieve through $400000$ checks $p_{i+4}^4<2p_i^4$ for every prime $p_i$ from $127$ up to the last prime below $396738$. Take $p_i\le x<p_{i+1}$. The product of the four primes exceeds $q$, so at least one prime $v$ does not divide $2q$. Then $q<v^4<2q$ contradicts $v^4\in J$ upon testing $u=1$.

For $2\le q<127^4=260144641$, any odd prime $v$ satisfying $q<v^4<2q$ must divide $q$. The active set consists of $v$ on the integer interval $\lfloor v^4/2\rfloor+1\le q<v^4$. Partition the range at these endpoints and retain only multiples of the product of the active primes. The counts with zero, one, two and three active primes are respectively $115927,68879,5531,112$. Other counts are zero. Each rejected modulus in the next step has an explicit pair of units $u,v$ with $uv^4\bmod 2q>q$ (the witness $v$ need only be a unit). The short search tests odd $3\le v<60$, sets $h=v^4\bmod 2q$, uses $u=1$ if $h>q$, and otherwise tests up to 40 integers $q/h<u<\min(q,2q/h)$ when $h>1$. The count remaining is 17. For each of these moduli compute $J$ by testing all lower units against all lower units, and test the fourth power of every lower unit. Negation gives every remaining case and the same fourth power. Fifteen moduli pass. Finally let $D=|G/J|$ and $s=|G^2J/J|$. A finite abelian group of exponent four is $C_2^b\times C_4^c$ with $2^c=s$ and $2^b4^c=D$. The supplied integer certificate implements each step.\end{proof}
The same argument decides existence effectively for every fixed even exponent $d$. Use $d$ primes in $(x,2^{1/d}x)$ at $x=q^{1/d}$, and test $G^d\subseteq J$ on the finite initial segment. Dusart gives such primes effectively by choosing $b>1$ rational with $b^d<2^{1/d}$ and $1/(25\log^2 x)<b-1$, and applying his bound at $b^i x$, $0\le i<d$. This is an algorithm for each fixed $d$. The displayed list is the execution for $d=4$.
\section{Simultaneous quadratic conditions}
A sign class is a nonempty prescription of the values of finitely many
quadratic characters, away from their ramified primes. Its \emph{internal
rank} is the codimension of its image in $G/G^2$ over $\F_2$.
\begin{theorem}\label{gap}
On a single sign class, the conditional density of the event is either
one or at most $5/6$. The possible denominators at the two endpoints are
\[
\begin{array}{c|l}
1&2,3,4,6,10,12,15,20,28,42,60\\
5/6&28,35,42,52,130,420 .
\end{array}
\]
This is an existence list for each density. For fixed $a$, exactly two projected affine cells of internal rank five reach either endpoint, both with density $5/6$ at $q=420$. Sign prescriptions with the same image are counted once.
No class of higher internal rank reaches $5/6$.
\end{theorem}
\begin{proof}
Work in the compositum of $K$ with the prescribed quadratic fields.
The conditions cut out a coset of a subgroup, and the projection to
$G$ has equal-size fibres over its image. The projected subgroup contains
$G^2$, since the square of any lift satisfies all the homogeneous signs.
Conversely, each affine subspace of $G/G^2$ is cut out by quadratic
characters, by extending a basis of its direction space to a basis of
$G/G^2$. Chebotarev gives uniform probabilities. Inversion acts trivially
on this quotient, multiplication by $\alpha$ translates it, and
negation exchanges the two halves. It suffices to count the fraction
in the lower half on every affine subspace.

\smallskip\noindent\textit{Removing prime powers.}
Write $M=2^b\prod_{\ell\in P}\ell^{a_\ell}$ with $P$ a set of odd primes.
If $b\ge4$, the unit $1+M/2$ is a square. It is $1$ at each odd
prime power and $1\bmod 8$ at the even factor. For the latter claim,
start with the root $1$ modulo eight. Given a solution $x$ modulo
$2^j$, $j\ge3$, one of $x$ and $x+2^{j-1}$ solves the congruence
modulo $2^{j+1}$, since their squares differ by $2^j$ modulo
$2^{j+1}$. This proves existence without prescribing a compatible
lift of a particular root. The multiplier translates every unit by $M/2$,
so each square coset is balanced.
For $1\le b\le3$ put $M_0=2^b\prod_{\ell\in P}\ell$ and $E=M/M_0$.
Every unit $u$ of $M_0$ has the $E$ lifts $u+jM_0$, $0\le j<E$.
Reduction identifies the two square-class groups, since the kernel
has odd order. Of the lifts, $(E-1)/2$ are on each side with one
additional lift on the side of $u$. The conditional mean of $e$ is
therefore divided by $E$. If $E>1$ its absolute value is at most
$1/3$. Henceforth $M=M_0$. The rank of the full quotient is
$|P|+b-1$ by the Chinese remainder theorem.

\smallskip\noindent\textit{A bound for every atom.}
Write $R_M(\chi)=\varphi(M)^{-1}\sum_{u\in G}e(u)\chi(u)$.
The normalized indicator of a square coset is a sum of quadratic
characters with signs, by orthogonality on $G/G^2$. Thus its absolute
bias, and that of any average of cosets, is at most
$\sum_{\chi^2=1}|R_M(\chi)|$. Even characters vanish. An odd quadratic character
comes from a negative fundamental discriminant $-f$. At its minimal
even level $f$ if $f$ is even, $2f$ otherwise, its absolute correlation is
\[
 R_f^*=\frac2{\varphi(f)}
       \left|\sum_{1\le j<f/2}\chi_{-f}(j)\right|
 \le \min\left(1,\frac{2\sqrt f}{\varphi(f)}(1+\log(f/2))\right).
\]
For odd $f$ the sum of the odd terms below $f$ is the complete sum
minus the even terms, giving the factor $-\chi_{-f}(2)$ of absolute
value one. To prove the bound, complete the interval modulo $f$.
The primitive Gauss sums have magnitude at most $\sqrt f$. The
absolute value of the sum of exponentials over the interval at
frequency $j\ne0$ is at most $1/|\sin(\pi j/f)|$, hence at most
$f/(2\min(j,f-j))$. The two halves together, after division by $f$,
contribute at most $\sum_{j\le f/2}1/j\le1+\log(f/2)$.

Doubling the minimal even level kills the correlation: the new lower
half consists of a whole old period, with the same units. For a new odd
prime $\ell$, sum over the lower half of the enlarged level, first
without excluding its multiples. There are $(\ell-1)/2$ whole old
periods and an old half-period. The removed multiples contribute
$\chi_{-f}(\ell)$ times the old half sum. Division by the enlarged
totient gives the factor $|1-\chi_{-f}(\ell)|/(\ell-1)$.
Consequently the only conductors needed, with $S\subseteq P$ and
$u=\prod_{\ell\in S}\ell$, are
\[
 b=1:\ f=u,\ u\equiv3\bmod4,\qquad
 b=2:\ f=4u,\ u\equiv1\bmod4,\qquad
 b=3:\ f=8u .
\]
Indeed these are the negative fundamental discriminants of the required
two-part. The exact upper bound used in the second sieve step is
the sum of the displayed majorants of $R_f^*$ times the preceding
induction factors over $\ell\in P\setminus S$.

\smallskip\noindent\textit{A finite search without a class-number table.}
Bound each new numerator by two, replace $f$ by $M$ inside the
logarithm, and sum over all subsets, including the inadmissible ones.
The numerator for a prime included in $S$ contributes $\sqrt\ell$.
The factors at two are $2,2,\sqrt2$ respectively. Thus the first bound is
\[
 U_b(P)=c_b(1+\log(M/2))
               \prod_{\ell\in P}\frac{\sqrt\ell+2}{\ell-1},
 \qquad (c_1,c_2,c_3)=(2,2,\sqrt2).
\]
It decreases in each prime considered as a real variable. The logarithmic
derivative with respect to $\log\ell$ equals
\[
 (1+\log(M/2))^{-1}+\frac{\sqrt\ell}{2(\sqrt\ell+2)}
                     -\frac{\ell}{\ell-1}<0
\]
since $M/2\ge3$ when there is a prime variable. With the first eight
odd primes the upper bounds are respectively below $0.633,0.655,0.479$
using the roundings below. Each additional prime $x\ge29$ decreases
the bound: we have $1+\log(M/2)>10$ at eight primes, so the ratio is
at most $(1+(\log x)/10)(\sqrt x+2)/(x-1)$. At $29$ this is
less than $0.36$, and its logarithmic derivative is bounded by
$1/10+1/2-1<0$. Thus $|P|\le7$ suffices.

For fixed $b$ and $k=|P|$, start with an empty increasing list.
Try each successive odd prime and complete the list temporarily with
the smallest possible remaining primes. Stop that loop when the
rounded upper bound is below $2/3$. Otherwise recurse with the chosen
prime fixed. Monotonicity of the unrounded bound justifies stopping,
and the bound tends to zero with the next prime. Round square roots
up by $(\lfloor1000\sqrt n\rfloor+1)/1000$ and bound $\log x$
above by $(7/10)\lceil\log_2\lceil x\rceil\rceil$ for $x\ge1$.
The first floor is computed by integer square root and the ceiling
of the base-two logarithm by the bit length of $\lceil x\rceil-1$.
The second filter uses the character-by-character bound above and
Euler's criterion for the factors at missing primes. All comparisons
are rational. Each entry gives the counts after the first and second
filters. The dash excludes $M=2$.
\[
\begin{array}{c|rr|rr|rr}
 &\multicolumn{2}{c|}{b=1}&\multicolumn{2}{c|}{b=2}
 &\multicolumn{2}{c}{b=3}\\
 k&\text{first}&\text{second}&\text{first}&\text{second}&\text{first}&\text{second}\\\hline
0&-&-&1&1&1&1\\
1&120&40&136&60&79&67\\
2&1030&131&1169&183&643&293\\
3&3084&127&3518&191&1874&423\\
4&4292&43&4863&90&2456&228\\
5&2932&6&3271&12&1544&39\\
6&919&0&1016&0&411&0\\
7&88&0&100&0&28&0
\end{array}
\]
For each of the $1935$ surviving levels, enumerate the odd units
below $M/2$. Index a counter by their nonsquare bits at the primes
of $P$ in increasing order, followed by the bits $[x\equiv3\bmod4]$
if $b\ge2$ and $[x\equiv3,5\bmod8]$ if $b=3$. These characters
give coordinates by the Chinese remainder theorem. Each counter
has denominator $\varphi(M)/2^{k+b-1}$. If all are strictly below
$5/6$ of this denominator, every affine average is smaller too.
For the remaining levels, start with the zero subspace. For each
nonzero bit vector $v$, adjoin $W\cup(v+W)$ for all previously
obtained $W$ not containing $v$, discarding duplicates. Induction
over the vectors gives all spans. Enumerate each translate once by
requiring its translating vector to be its least member. For a translate
of size $t$ and counter sum $a$, retain it precisely if
$6a\ge5t\varphi(M)/2^{k+b-1}$. The resulting counts of projected cells by internal rank are
\[
\begin{array}{c|rrrrr}
 r&1&2&3&4&5\\\hline
 1&6&17&16&4&0\\
 5/6&2&10&3&1&2
\end{array}
\]
There are no further retained values. Grouping these cells by $q=M/2$
gives the two lists in the theorem. The supplied program
\texttt{sign\_cells.py} records every retained cell, its rank and its
denominator.
\end{proof}

The restriction to a single class is essential. At $q=2$ the event is
a quadratic sign. Adjoin three more signs so that all four are independent. Take all outcomes satisfying the event, together with those missing
it on which the three added signs are positive. The conditional
probability is $(1/2)/(1/2+1/16)=8/9$.

\section{The weighted conclusions and their minimal field}\label{sec:weighted}
The preceding sections detect a zero. We now ask what information is
needed to recover the first product coefficient at that zero.
This also separates the two printed versions of Sun's question.
Write $(d/p)$ for the Legendre symbol. For $a\in\Q$ and an odd prime $p$ at which $a$ is integral, set
\[
 E_j(X)=\binom Xj\binom{-1-X}j,\qquad
 h_j=4^{-j}\binom{2j}j E_j(a),\qquad
 \mathcal L=\sum_{j=0}^{p-1}2^{-j} E_j(a).
\]
Put
\[
 S=\sum_{j=0}^{p-1}h_j,\quad
 T=\sum_{j=0}^{p-1}\frac{h_j}{j+1},\quad
 U=\sum_{j=0}^{p-1}\frac{h_j}{2j-1}.
\]
These sums are $p$-integral. Indeed, the two central binomial quotients
are Catalan numbers and, for $j\ge1$, twice the preceding Catalan
number, respectively. For a nonsquare integer $d$, call $p$ inert or
split according as $(d/p)$ is $-1$ or $1$.

At $x=1/2$, Conjectures~5.50 of~\cite{sunA} and 2.40 of~\cite{sun20}
ask whether vanishing of $\mathcal L$ modulo $p$ at inert primes implies
$S\equiv c\mathcal L^2\pmod{p^3}$ there. At $m=4$, Conjectures~5.51
of~\cite{sunA} and 2.41 of~\cite{sun20} assume that $p^2\mid S$
at inert primes. Their respective inert conclusions require
$ST\equiv cp^2$ and $SU\equiv cp^2\pmod{p^3}$. Each assertion allows
its own rational constant, independent of $p$ and tested where it is
$p$-integral. The earlier version also asks for $U\equiv CS\pmod p$
on split primes. We verify the premises below at every admissible
inert prime of the examples. The contradictions persist after removing
any finite set of primes.

\begin{lemma}[Local products]\label{lem:products}
Let $r$ be the least nonnegative residue of $a$, and put $u=(a-r)/p$.
For odd $r$ put $D_r=P'_r(0)$. Then
\begin{align*}
 \mathcal L&\equiv0\pmod{p^2},&
 S&\equiv p^2u(u+1)/D_r^2\pmod{p^3},\\
 ST/p^2&\equiv u(u+1)/(a(a+1))\pmod p,&
 SU/p^2&\equiv-2u(u+1)\pmod p.
\end{align*}
For even $r$, $\mathcal L$ and $S$ are units.
\end{lemma}
\begin{proof}
The unweighted local evaluations are related to Sun's formulas
\cite[Theorem~2.1]{sunS}. For a related product with the second sum cut at $p-2$, see also \cite{sunII}. We give a polynomial
proof including the last terms.

Write $h=(p-1)/2$. For $0\le j<p$, the polynomial defining $\mathcal L$ in its
upper argument takes the value $P_j(0)$ at $j$. Indeed the coefficient
of $z^i$ in $P_j(1-2z)$ is $(-1)^i\binom ji\binom{j+i}i$, by expanding
Rodrigues' formula $\frac1{j!}(d/dz)^j[z^j(1-z)^j]$. At odd $r$ its
two roots $r$ and $r-p$ follow by reflection as in Section~1. Their
product of linear factors divides this polynomial over $\Z_{(p)}$.
At $a$ the factors are $pu$ and $p(u+1)$. For even $r$ the evaluation
at $r$ is a unit, as is its square.

For the polynomial $\mathcal F_p$ of Section~1, all terms with index larger
than $h$ vanish modulo $p$. Indeed $j!$ is a unit and $(2j)!$ is divisible by $p$ for $h<j<p$.
For $j=h$, the coefficient of $X^{2h}$ in $E_h(X)$ is
$(-1)^h/(h!)^2$. As $\binom{p-1}h=\prod_{i=1}^h(p-i)/i\equiv(-1)^h$
and $4^h=2^{p-1}\equiv1$, the remaining leading coefficient is
$4^{-h}(-1)^h\binom{2h}h/(h!)^2\equiv1/(h!)^2$. The $h$ pairs of
roots just described for $\mathcal F_p$ use all $2h$ degrees after reduction.
Consequently
\[
 \mathcal F_p(X)\equiv(h!)^{-2}\prod_{i=0}^{h-1}(X-2i-1)^2\pmod p.
\]
First divide $\mathcal F_p$ over $\Z_{(p)}$ by $(X-r)(X-r+p)$, then reduce the
quotient. Monic division commutes with reduction. At $r=2s+1$ its
residue is
\[
 \left(\frac{2^{h-1}s!(h-1-s)!}{h!}\right)^2
 =\frac{2^{2h-2}}{(h-s)^2\binom hs^2}\equiv D_r^{-2}\pmod p.
\]
In fact $h-s\equiv-r/2$, $2^{2h}\equiv1$ and
$\binom hs\equiv(-1)^s4^{-s}\binom{2s}s$.
The last congruence for the binomial follows by multiplying
$\prod_{i=1}^s(-(2i-1)/(2i))$. To obtain the derivative relation,
differentiate the generating series
$Y=\sum_{j\ge0}P_j(x)t^j=(1-2xt+t^2)^{-1/2}$.
Direct substitution gives
$(1-x^2)\partial_x Y=tY+(t^2-xt)\partial_t Y$.
Comparing coefficients of $t^r$ yields
$(1-x^2)P'_r=r(P_{r-1}-xP_r)$. At zero this gives
$D_r=rP_{r-1}(0)$, a unit. Evaluating the two removed factors proves
the assertion for $S$.

To compute $T$ modulo $p$, replace $a$ by $r$ in its integral
coefficients. All terms after $r$ then vanish. Since $r\le p-2$,
integration of the terminating square in Section~1 gives
\[
 T\equiv\int_0^1 P_r(\sqrt{1-z})^2\,dz
 =2\int_0^1 xP_r(x)^2\,dx\pmod p.
\]
These are identities of rational numbers before reduction. To
evaluate the integrals, write $I_j=\int_0^1P_r(x)P_j(x)\,dx$.
Subtracting the two Legendre equations after cross multiplication
and evaluating the boundary term gives
\[
 [r(r+1)-j(j+1)]I_j
 =\big[(1-x^2)(P_r P'_j-P'_rP_j)\big]_0^1=D_rP_j(0).
\]
Evaluating $(r+1)P_{r+1}=(2r+1)xP_r-rP_{r-1}$ at zero gives $P_{r+1}(0)=-D_r/(r+1)$. Hence
$I_{r-1}=D_r^2/(2r^2)$ and $I_{r+1}=D_r^2/(2(r+1)^2)$.
Multiplying $(2r+1)xP_r=(r+1)P_{r+1}+rP_{r-1}$ by $2P_r$ and
integrating over $[0,1]$ gives $D_r^2/(r(r+1))$ for the required
integral with factor $2$. This simplification takes place over $\Q$
even if $p\mid 2r+1$.

Finally put $w=a(a+1)$. The successive-term identity
$2(j+1)^3h_{j+1}=(2j+1)(j(j+1)-w)h_j$ gives
\[
 \frac{2(j+1)h_{j+1}}{2j+1}+\frac{2wh_j}{j+1}
 =\left(\frac{j}{j+1}+\frac{(2j+1)w}{(j+1)^2}\right)h_j
 =2jh_j-2(j+1)h_{j+1}.
\]
Summing from $0$ to $p-2$ gives
$U+S+2w(T-h_{p-1}/p)=-2(p-1)h_{p-1}$.
Both upper binomials in $h_{p-1}$ vanish modulo $p$, since their
residues $r,p-1-r$ are below $p-1$. The central binomial supplies a
third factor $p$. Thus $U\equiv-2wT\pmod p$, proving both products.
\end{proof}

\begin{theorem}[Joint detection of the product coefficient]\label{th:joint}
Let $a=-A/q$ be in lowest terms, $q\ge2$. At a prime with $p^2\mid S$
attach the rational pair whose reduction equals $(ST/p^2,SU/p^2)$
as specified below, and otherwise attach a separate null symbol.
A field determines the label if a fixed function on its Frobenius
conjugacy classes takes these values in the finite list of rational
pairs together with the null symbol. With $K=\Q(\zeta_{2q})$, the smallest finite Galois field determining
this label outside finitely many primes is
\[
 K^{J_*},\qquad
 J_*=\begin{cases}
 \{1\},&q\text{ odd or } q=2,\\
 \{1,q-1\}\pmod{2q},&q>2\text{ even}.
 \end{cases}
\]
Its degree is $\varphi(q)$ for $q>2$ and two for $q=2$.
For $q>2$, conditional on $p^2\mid S$, each of the $\varphi(q)/2$
distinct pairs occurs with relative density $2/\varphi(q)$.
\end{theorem}
\begin{proof}
For $p>|A|+q$ let $b$ be the least positive representative of
$Ap^{-1}$ modulo $q$. Then $r=(bp-A)/q$ and $u=-b/q$. By the lemma,
the pair when $r$ is odd is
\[
 \left(\frac{b(q-b)}{A(q-A)},\frac{2b(q-b)}{q^2}\right).
\]
Two numerators $b(q-b)$ agree precisely for $b'=b$ or $b'=q-b$,
since the difference factors as $(b-b')(q-b-b')$. Distinct rational
labels also have distinct reductions outside finitely many primes.

In $G$ the classes producing the same unordered pair $\{b,q-b\}$
form a coset of $B=\{v:v\equiv\pm1\pmod q\}$. Negation exchanges
the event and its complement. Hence precisely half of each coset
contributes the pair. Equidistribution gives the stated densities.
A translation preserving all labels must preserve the pair at any
one non-null class, so belongs to $B$. Within $B$ it must also
preserve the half-interval sign of Section~1. For odd $q$ or $q=2$,
$B=\{1,-1\}$ and only $1$ works. For even $q>2$ the two additional
elements are $1+q$ and $q-1$. Multiplication by the first adds $q$
to any unit, exchanging halves. Multiplication by the second is its
negative and preserves halves. This proves the formula for $J_*$.
The fibre-product argument of Theorem~\ref{th:degree} forces any
determining field to contain $K^{J_*}$, and the label factors through
its Galois group. Dividing $\varphi(2q)$ by $|J_*|$ yields the degree.
\end{proof}

\begin{corollary}[The inert hypotheses at base four]\label{cor:inert}
For nonintegral $a=-A/q$ and nonsquare $d$, the inert premise of
either product conjecture holds outside finitely many primes if and
only if $(-1)^k e(\alpha)=1$ in the notation of Section~1 and
\[
\begin{array}{c|rrrrrr}
 q&2&3&4&6&10&12\\ \hline
 \operatorname{disc}\Q(\sqrt d)&-4&-3&-8&-4&-20&-24
\end{array}
\]
with the indicated matching column. Under this premise a single
rational constant for either inert product exists outside finitely
many primes exactly for $q=2,3,4,6$. The square prediction at $x=1/2$
fails for every such nonintegral parameter satisfying the premise.
\end{corollary}
\begin{proof}
Both the inert set and the vanishing set have density $1/2$. Each is,
apart from finitely many primes, a union of classes on the common
multiple of the character conductor and $2q$. Every reduced class
has positive density. Thus containment requires equality on these
classes. Equivalently $F_A$ must be the inert-field character
inflated to the common modulus. The character must factor through
$G$ since the sign does. In particular the minimal detecting field
has degree two. Theorem~\ref{th:quartic} leaves exactly the six
degree-two rows. For these rows the positive lower halves, reduced
modulo $2q$, are respectively
\[
 \{1\},\ \{1\},\ \{1,3\},\ \{1,5\},\ \{1,3,7,9\},\ \{1,5,7,11\}.
\]
These are the kernels of the displayed quadratic characters by
quadratic reciprocity. Hence $F_A(v)=(-1)^k e(\alpha)e(v)$, proving
the orientation condition and its converse. The lemma shows that
the linear premise has the same test.
By Theorem~\ref{th:joint} the pair is unique exactly for
$\varphi(q)\le2$ in the six columns. If two rational values occur
on infinite progressions, one rational constant cannot represent
both since the numerator of a fixed nonzero rational number has
only finitely many prime divisors. Finally $u(u+1)=-b(q-b)/q^2$ is
a unit for $p>q$. Thus $S$ has valuation two at every sufficiently
large inert prime, whereas $c\mathcal L^2$ has valuation at least four wherever
$c$ is integral.
\end{proof}

\begin{corollary}[Counterexamples with the original quantifiers]\label{cor:sun}
The universal assertions of \cite[Conjectures~5.50--5.51]{sunA}
and \cite[Conjectures~2.40--2.41]{sun20} are false.
\end{corollary}
\begin{proof}
Take $a=-1/q$. The following inert progressions exhaust the inert
primes for each indicated $d$:
\[
\begin{array}{cc|c|c|cc}
q&d&p\bmod 2q&b&ST/p^2&SU/p^2\\ \hline
10&-5&11,19&1,9&1&9/50\\
10&-5&13,17&7,3&7/3&21/50\\
12&-6&13,23&1,11&1&11/72\\
12&-6&17,19&5,7&35/11&35/72
\end{array}
\]
Here the last two entries denote residues modulo $p$.
For each listed lift $bp\equiv1+q\pmod{2q}$ and $0\le bp-1<pq$.
Consequently $r$ is odd even without a size restriction, and the
premises hold for every required prime. Substitution of each $b$ in
the local formulas gives the table. Each progression contains infinitely
many primes, so the preceding proof rules out every constant. For the
split assertion of 2.41 take $a=1,d=-1,m=4$. Only $h_0=1,h_1=-1$
survive, giving $S=0$ and $U=-2$ identically. At the infinitely many
primes $p\equiv1\pmod4$ no fixed $C$ can give $U\equiv CS\pmod p$.
\end{proof}

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{density\_gap/} of that
archive, and the paths below are relative to it.

The supplementary script \texttt{products.py} checks the local formulas
through $p=101$, the two examples through $p=1000$, and joint labels
through denominator $200$. These checks are independent of the
infinite-progression argument.

The two finite enumerations use only the standard library of Python
3.10 or later. Run \texttt{python quartic\_detectors.py} and
\texttt{python sign\_cells.py} in the verification directory without
disabling assertions. The first records the fifteen groups and the
second the sieve counts and affine fibres. The reduction to finitely
many cases above is part of the proof. Neither enumeration uses a
statistical sample of primes.

The directory \texttt{independent/} holds two programs written for
the revision of December 2026 independently of those above. The
script \texttt{check\_local\_products.py} confirms
Lemma~\ref{lem:products} exactly for $529$ pairs
$(a,p)$ with $p<150$ and Corollary~\ref{cor:sun} at every inert prime
below $400$ for denominators $10$ and $12$. The program
\texttt{vb\_finite\_checks.c} repeats both enumerations by other
algorithms. For Theorem~\ref{th:quartic} it tests every modulus
$2\le q<127^4$ and finds exactly the fifteen denominators of the
table and their groups. For Theorem~\ref{gap} it enumerates all
affine subspaces of $G/G^2$ for $2\le q\le30\,000$: every cell whose
fraction in the lower half is at least $5/6$ has fraction exactly $1$
or $5/6$, with the counts and denominators of the theorem.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical exploration, preparation
of the text, revision of arguments and computational checks. Claude assisted with
an independent verification pass in December 2026 and with the programs
in \texttt{independent/}. The
supplement records the scope of the calculations. The manuscript
does not claim formal verification of the proofs.

\end{document}